\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Minimum hulls for odd polygons]{The cost of whole-side connectivity for\\ odd regular polygons near the disk limit}
\begin{abstract}
Let $H_k(n)$ be the least convex hull area of a connected
arrangement of $n$ regular $k$-gons of apothem one half,
with disjoint interiors and whole-side adjacencies. For odd
$k$ we determine the order of the excess over $\sqrt3\,n/2$,
uniformly in the two parameters. Up to an additive constant
the excess has order $\sqrt n+n/k$ if three does not divide
$k$, and $\sqrt n+n/k^2$ otherwise. The lower bounds follow
from the angular defects of truncated Voronoi cells. In the
second case the upper bound requires joining long rows with
only a quadratic error in their relative position. We give
an explicit thirty-step connection period. The same orders hold
even for paths without any additional contacts.
\end{abstract}
\maketitle

\section{Introduction}
A regular polygon animal consists of congruent cells with
disjoint interiors, connected by whole shared sides
\cite{KK,K}. Consider the minimum hull problem of
 \cite[II.10 and II.11(6)]{K}. Normalize the apothem to
$1/2$, so the distance between centres across a shared side
is one. Divide the area by $(k/4)\tan(\pi/k)$ to express the
answer in cells. Let $H_k(n)$ denote the minimum Euclidean
area of the convex hull of the union. Put
\[
 D=\sqrt3/2,\qquad
 q_k=\begin{cases}k^{-2}&3\mid k,\\k^{-1}&3\nmid k.\end{cases}
\]

\begin{theorem}\label{main}
There are absolute constants $c,C>0$ such that for every odd
$k\ge5$ and every $n\ge1$,
\[
 c(\sqrt n+nq_k)-C\ \le\ H_k(n)-Dn\
                     \le\ C(\sqrt n+nq_k).
\]
The upper bound holds even if the contact graph must be a
path and every contact a whole side.
\end{theorem}

In particular the transition between a boundary term and a
term proportional to the number of cells occurs at order $k^4$
for odd multiples of three, compared with $k^2$ for the other
odd integers. This concerns the excess over the bulk disk term.
For fixed $n$ the difference from the actual disk minimum is
a different quantity \cite{W}. For even $k$ a reduction to
translates is available \cite{E}. For odd $k$ two orientations
are forced, and the local directions of the shared sides matter
even far from the boundary.

For comparison, if connectivity is dropped one can always put
the centres on a triangular lattice of spacing $\sec(\pi/k)$.
A nearly square patch of this lattice, truncated to size and
enlarged by a circumdisk,
has area at most $Dn+O(\sqrt n+n/k^2)$. Thus for $3\nmid k$
and $n/k^2\to\infty$, as odd $k\to\infty$, the larger order
$n/k$ is caused by the adjacency requirement. We do not
determine the exact leading coefficient for fixed odd $k$
or classify the finite minimizers.

\section{A quantitative local packing estimate}
All centres have mutual distances at least one. For any such
finite set, cut each Voronoi cell by the disk of radius
$R=1/\sqrt3$ about its centre $z$. Call the resulting area
$D+\delta_z$. The following estimates include boundary cells.

\begin{lemma}\label{local}
One has $\delta_z\ge0$. If $\delta_z$ is sufficiently small,
there are six other centres at distances $1+O(\delta_z)$
from $z$, with directions differing from a rotated regular
hexagon by $O(\delta_z)$. Every unit neighbour is among these six.
All implied constants are absolute.
\end{lemma}
\begin{proof}
Each centre at distance $l<2R$ cuts off an open cap of
half-angle $a=\arccos(l/(2R))\le T=\pi/6$. The interiors
of these caps are disjoint. Indeed a common interior point
would be within distance strictly less than $R$ of three
centres, impossible since some two of their directions there
make an angle at most $2\pi/3$ and their distance would be
less than one. The same argument on the bounding circle,
with distance $R$ to $z$ and strictly less to the other two,
excludes overlap of the open arcs.

In units of $R^2$ a cap has area $g(a)=a-\sin a\cos a$.
Put $h=g(T)/T$. Then $ha-g(a)\ge c_0 a(T-a)$ for some
$c_0>0$. Indeed $g$ is strictly convex on this interval
with $g(0)=g'(0)=0$ and $g'(T)>h$, so the ratio to $a(T-a)$
extends with positive endpoint values. Since
$R^2(\pi-6g(T))=D$,
\[
 \delta_z/R^2=h\Big(\pi-\sum a\Big)+\sum(ha-g(a)).
\]
Consequently $\pi-\sum a$ and $\sum\min(a,T-a)$ are both
$O(\delta_z)$, using $T\min(a,T-a)\le2a(T-a)$.
Rounding each half-angle to zero or $T$ therefore gives
exactly six copies of $T$ when the deficit is small.
These six arcs alone leave total gap $O(\delta_z)$,
which proves the direction estimate. The distance estimate
follows from $l=2R\cos a$, and unit neighbours have $a=T$.
\end{proof}

\section{Two obstructions}
Write $t=\pi/k$. Reflection across a shared side takes the
cell at the origin to a translate of its negative. Since $k$
is odd the two orientations are distinct. Every cell thus has
one of two types. Two of the same type have distance at least
$(1+\sec t)/2$: the difference body of one cell has this
apothem, since its side normals are the union of the original
and opposite normals, with support $1/2+\sec(t)/2$ there.
In the seven centres of Lemma~\ref{local} consider the central
one and two successive neighbours. All three distances are
$1+O(\delta_z)$ and two types coincide. It follows that
\[
                         \delta_z\gg k^{-2}
\]
for every centre, including those above the smallness threshold.

Suppose now $3\nmid k$. At a centre incident to two whole
sides shared with neighbours, their directed angular separation
is $2at$ for some integer $a$. For small $\delta_z$ it differs
from $b\pi/3$ for some $1\le b\le5$ by $O(\delta_z)$.
But $|6a-bk|\ge1$ since $k$ is prime to six. Thus
$\delta_z\gg k^{-1}$ at every such centre. A spanning tree
has maximum degree at most six by the unit distance constraint.
If $m$ vertices have degree at least two, then
$2(n-1)\le n-m+6m$. In either residue class this proves
\[
                  \sum_z\delta_z\ge c_1 n q_k-O(1).
\]

Let $P$ be the hull of the centres, $p$ its perimeter
(counted twice on a segment), and $H$ the hull area of the
animal. The truncated cells have disjoint interiors and
lie in the outer parallel body of $P$ of radius $R$. The
hull of the animal contains the corresponding body of radius
$1/2$. Hence
\[
 H\ge Dn+c_1 n q_k-(R-1/2)p-O(1).
\]
On the other hand Oler's inequality \cite{O} gives
$|P|\ge D(n-1-p/2)$, so
$H\ge Dn+(1-D)p/2-O(1)$. Take a convex combination giving
positive coefficients to both $nq_k$ and $p$. Since the
disjoint inscribed disks fit inside a disk of radius
$p/2+1/2$ about any one centre, $p\ge\sqrt n-1$. This
proves the lower bound.

\section{Rows and their connections}
It suffices for now to treat sufficiently large odd $k$.
Choose $\alpha$ nearest to $\pi/6$ among odd multiples of
$t/2$, so $|\alpha-\pi/6|\le t/2$. Write $c=\cos\alpha$,
$s=\sin\alpha$. Orient the two types $A,B$ so that the
available directions at $A$ are $-\alpha+2t\mathbb Z$
and at $B$ they are $-\alpha+t+2t\mathbb Z$. In particular
a pair of steps at angles $-\alpha,\alpha$ starting at
$A$ translates it by $(2c,0)$. The rows will consist of
repetitions of this pair.

The challenge is to join the rows without accumulating an
error of order $t$ per row when $3\mid k$. For that case
the ideal row has $s=1/2$. The necessary relative translation
of the rows will be produced far below their right ends,
where a few steps can turn freely. All angles below are
directed from the positive horizontal axis.

\begin{lemma}\label{period}
There is a walk of thirty whole-side steps starting at $A$,
ending at $A$, with displacement $V=(28c+x,y)$ satisfying
\begin{equation}\label{clear}
 |x|\le E,\quad |s-1/2|\le E,\quad \sec t\le1+E,\quad
          1+10E\le y=1+O(E),
\end{equation}
where $E=6t^2$ for $3\mid k$ and $E=160t$ otherwise.
Its limiting angles, numbered from zero, are
\[
 \theta_i=
 \begin{cases}
 -\pi/2 & i=3,9,\\
 -\pi/6 & 0\le i\le12,\ i\ne3,9,\\
 \pi/6 & 13\le i\le29 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
Suppose $3\mid k$. Then $\alpha=\pi/6$ exactly.
Use $\theta_i+a_i t$ with the offsets in this table.
\[
\begin{array}{c|rrrrrrrrrrrrr}
 i&0&1&2&3&4&5&6&7&8&9&10&11&12\\ \hline
 a_i&0&1&0&8&0&1&0&-1&0&-8&0&-1&0
\end{array}
\]
For $13\le i\le29$ give odd positions offset zero, and
the first four even positions offset $1$, the last four
offset $-1$. Since $k/3$ is odd, the direction grids are
respected at each step. There are seven unmodified descending
oblique steps and nine unmodified ascending ones. Pairing
the opposite offsets gives
\[
 V=\big(D(16+12\cos t),\,1+2\cos t-2\cos(8t)\big).
\]
Thus $x=-6Dt^2+O(t^4)$ and $y=1+63t^2+O(t^4)$, as required.
The two almost vertical steps supply the additional height.

Otherwise rotate all limiting steps by $100t$ and round each
to the nearest direction available at that step. The total
rounding error has norm at most $30t$. The unrotated limiting
sum is $(28D,1)$, and $28|c-D|\le14t$. Thus
$|x|\le144t+O(t^2)$ and
$y\ge1+(2800D-30)t-O(t^2)$, proving \eqref{clear}.
\end{proof}

\begin{figure}
\centering
\begin{tikzpicture}[scale=.115,line join=round]
\foreach \j in {0,1,2}{
 \begin{scope}[shift={({24.24871*\j},\j)}]
 \draw[very thick,blue!65!black] (0,0)
   \foreach \i in {1,...,24}{-- ({-.8660254*(2*\i-1)},-.5) -- ({-1.7320508*\i},0)};
 \draw[thick] (0,0)--(.866,-.5)--(.866,-39.5);
 \fill (0,0) circle (.55) (.866,-39.5) circle (.55);
 \ifnum\j<2
 \draw[very thick,red!65!black] (.866,-39.5) -- ++(2.598,-1.5)
 -- ++(0,-1) -- ++(4.330,-2.5) -- ++(0,-1)
 -- ++(2.598,-1.5) -- ++(14.722,8.5);
 \fi
 \end{scope}
}
\node[above] at (0,2.5) {rows};
\node[right] at (25.1,-18) {link};
\node[below] at (14,-47) {two periods of the connecting path};
\end{tikzpicture}
\caption{Limiting centre paths. Consecutive rows are shifted
fourteen pairs to the right. Only the right ends are connected.
The limiting contacts between rows open for finite large $k$.}
\label{fig}
\end{figure}

For integers $J,L\ge1$ take $J$ rows with right endpoints
$P_j=jV$, $0\le j<J$. Relative to $P_j$ use the centres
\[
 (-2ic,0)\quad(0\le i\le L),\qquad
 (-(2i+1)c,-s)\quad(0\le i<L),
\]
of types $A,B$ respectively. Attach to $P_j$ a link of forty
steps, the first at $-\alpha$ and the remaining thirty-nine
at the available directions nearest to $-\pi/2$ (break ties
consistently). Its first new centre simply extends the row.
Its last centre $Q_j$ has type $A$. Use Lemma~\ref{period}
to join $Q_j$ to $Q_{j+1}$ for $0\le j<J-1$.
See Figure~\ref{fig}.

\begin{lemma}\label{separate}
For all sufficiently large odd $k$, independently of $J,L$,
all pairs of centres except the prescribed neighbours have
distance greater than $\sec t$.
\end{lemma}
\begin{proof}
Include the first link step in each row. Within a row
nonconsecutive horizontal separations are at least $2c$.
For rows at least two apart the vertical separation is
at least $2y-s$. In adjacent rows, pairs of like type have
vertical separation $y$. Unlike types have either vertical
separation $y+s$ or separation $y-s$ with horizontal difference
an odd multiple of $c$ plus $x$. In the latter case
\[
 (c-|x|)^2+(y-s)^2
 \ \ge\ 1-2E+(1+10E)8E\ >\ (1+E)^2,
\]
using $c^2+s^2=1$ and $y-2s\ge8E$.

We give details of the remaining separations in the limiting
picture. All strict margins persist since the links and periods
have fixed lengths. Relative to $P_j$, the extended row ends
at $(D,-1/2)$ and the link continues vertically down to
$(D,-39.5)$. The new points from height $-1.5$ downwards
are separated from earlier rows by at least $28D$ horizontally,
and from later ones by at least two vertically. In their own
row only the top vertical step is incident to the extended
end, and all other cross distances are at least $1.5$.
Vertical links are spaced $28D$ apart. These comparisons
are uniform: the horizontal increment between row ends stays
above $23$, the vertical increment above one, and the row
extends only to the left of its extended end.

Each period lies in the horizontal interval between consecutive
link bottoms. Its height relative to $P_j$ is at most $-38.5$.
It stays far below rows of index at least $j$ and far to the
right of earlier rows. Links outside its two endpoint lines are separated horizontally
by at least $28D$, so only its two endpoint links need checking.
The first step descends by $1/2$, the last ascends by $1/2$,
and all vertices except the first and last neighbours of the
endpoints have horizontal distance at least $2D$ from both
endpoint lines. Thus the first and last neighbours are at
vertical distance at least $1.5$ from the link vertices above
the corresponding bottoms. Within the repeated periods any
two consecutive steps advance horizontally by at least $2D$
unless one is vertical. In the latter case their sum has
length $\sqrt3$. Any three successive steps advance by at
least $2D$, and the limiting horizontal advance is nonnegative
at each step. For finite large $k$ these short comparisons
persist, and blocks of three to five steps still advance by
more than $1.5$, covering all longer intervals by concatenation.
This proves all required clearances.
\end{proof}

\section{Counting cells and area}
The preceding construction gives a tree. We can in fact
join the rows into a single path at the same cost. Take
$J=\lceil\sqrt n\rceil$, $L=\max(4000,\lceil n/(2J)\rceil)$,
and extend every row on the left by one step to a centre
of type $B$. Its position is $P_j+U$ with
$U=(-(2L+1)c,-s)$. Keep the right links and connecting
period only for the pairs $(0,1),(2,3),\ldots$ of complete
row indices. For the pairs $(1,2),(3,4),\ldots$ join the
left ends instead, as follows.

The half-turn $z\mapsto (J-1)V+U-z$ takes the family of
extended rows to itself, reversing the row indices and
exchanging the types. Thus the whole-side condition is
preserved. Take the half-turn images of the right connections
of the corresponding reversed pairs. The proof of
Lemma~\ref{separate} still applies on each side, since an extra
half pair on the left does not change any row separation or
bring it closer to the right connections of later rows.
For clarity, the right-side construction with these rows
is a subset of the one with $L+1$ pairs. The two sets of
connections are disjoint with ample clearance: right connections
lie within distance $70$ of some $P_j$, and left ones within
$70$ of some $P_i+U$. All $P_j$ lie on the line through zero
parallel to $V$, and its distance from the translated line
is $|\det(V,U)|/|V|$.
For large $k$ we have $c>0.8$, $y\ge1$ and $|V|<26$, giving
\[
       |\det(V,U)|/|V|\ge ((2L+1)0.8-26)/26> 141.
\]
The alternating connections give a path, with no other contacts.

The rows alone supply at least $n$ cells. Every polygon lies
within bounded distance of the parallelogram generated by
$(-2Lc,0)$ and $(J-1)V$, since the link and period lengths
are absolute constants. Its perimeter is $O(\sqrt n)$ and
its area is
\[
       2Lc(J-1)y\le Dn+O(\sqrt n+nq_k)
\]
by Lemma~\ref{period} and the choice of $\alpha$. Enlarging
by a fixed disk costs $O(\sqrt n)$. Truncating the path to
$n$ cells proves the upper estimate for large odd $k$.

Finally each bounded exceptional $k$ allows a path of alternating
steps at angles $-t/2,t/2$ with the initial orientation chosen
accordingly. Nonconsecutive centres are separated horizontally
by at least $2\cos(t/2)>\sec t$ for $k\ge5$. Its hull lies
in a rectangle of bounded width and length $O(n)$.
Increasing the absolute constant for the finitely many small
$k$ completes the proof of Theorem~\ref{main}.

\medskip
The accompanying file \texttt{Item21OddMinimum.lean} checks
the period's parity and multiplicities, the modular obstruction,
the degree estimate, and inequalities for rounding cap angles,
separating rows and combining lower bounds. The Voronoi argument,
trigonometric estimates, construction and limiting comparisons
remain hand proofs.

\end{document}